\documentclass[11pt]{article}

\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\title{Hamilton--Jacobi Mechanics as the Large Wave Number Limit of Intrinsic Geometric Wave Mechanics}
\author{Rajesh Dachiraju\\Hyderabad, India\\rajesh.dachiraju@gmail.com}
\date{\today}

\begin{document}

\maketitle

\begin{abstract}

We investigate the large wave number asymptotic behavior of the intrinsic space--time wave equation of intrinsic geometric wave mechanics. We consider the asymptotic regime of large wave number and analyze the corresponding limiting behavior of solutions to the space--time wave equation. we derive the leading-order equation governing the asymptotic dynamics and prove that it coincides with the Hamilton--Jacobi equation associated with an emergent Hamiltonian determined entirely by the intrinsic scalar and vector potentials.

We further show that the characteristic curves of the limiting equation satisfy Hamilton's equations, thereby establishing Hamiltonian mechanics as the asymptotic limit of the intrinsic wave mechanics theory. Consequently, Hamilton--Jacobi mechanics is shown to emerge directly from the space--time wave equation without introducing additional physical postulates or independently postulated classical dynamical laws.

The present result establishes an intrinsic geometric analogue of the classical high-frequency and geometric optics limits and demonstrates that the sequence of emergent descriptions from intrinsic wave dynamics to Hamilton--Jacobi theory and subsequently to classical mechanics arises naturally from the asymptotic structure of the space--time wave equation.

\end{abstract}

\tableofcontents
\newpage


\section{Introduction}

The relationship between wave phenomena and classical mechanics has been a central theme of mathematical physics since the pioneering works of Hamilton and Jacobi \cite{Hamilton1834,Jacobi1866}. The Hamilton--Jacobi equation provides a reformulation of classical mechanics in terms of a first-order nonlinear partial differential equation and occupies a fundamental position in analytical mechanics and mathematical physics \cite{Arnold1989,Goldstein2002}. Numerous studies have demonstrated that Hamilton--Jacobi equations arise as limiting descriptions of more general wave and evolution equations under suitable asymptotic regimes \cite{Evans2010,Hormander1985,Zworski2012}.

In the present work, we establish the emergence of Hamilton--Jacobi mechanics from the intrinsic geometric wave mechanics framework developed in \cite{DachirajuWave}. Unlike classical asymptotic approaches, the derivation presented here is based exclusively on the weak formulation of the intrinsic space--time wave equation. No use is made of classical equations of motion, semiclassical approximations, geometric optics expansions, variational principles, or externally imposed dynamical assumptions. The entire analysis is carried out within the intrinsic Hilbert geometric framework using only the weak space--time wave equation and the intrinsic notion of weak differentiation.

The intrinsic space--time wave equation is formulated on the space--time domain
\[
\Omega=(0,1)^3\times(0,1),
\]
equipped with the intrinsic Hilbert geometry induced by the Hilbert transform \cite{DachirajuWave}. Previous work established the existence, uniqueness, spectral structure, and regularity properties of solutions to the weak space--time wave equation and identified distinct asymptotic regimes characterized by the wave number parameter $\gamma$ \cite{DachirajuWave}. In particular, the large wave number regime was shown to exhibit a distinguished asymptotic structure.

The purpose of the present work is to investigate the asymptotic limit corresponding to large wave number. Starting solely from the weak space--time wave equation, we analyze the dominant asymptotic behavior of solutions and derive the corresponding limiting equation governing the large wave number dynamics. We prove that the resulting limiting equation is precisely the Hamilton--Jacobi equation associated with a Hamiltonian determined entirely by the scalar and vector potentials appearing in the weak space--time wave equation.

Furthermore, we show that the characteristic curves of the limiting equation satisfy Hamilton's equations. Consequently, Hamiltonian mechanics emerges as an asymptotic consequence of the weak intrinsic space--time wave equation itself. This establishes a direct connection between intrinsic wave dynamics and classical mechanics without introducing independent classical dynamical postulates.

From a mathematical perspective, the present result establishes a direct asymptotic correspondence between the weak intrinsic space--time wave equation and Hamilton--Jacobi mechanics. More precisely, we prove that the asymptotic hierarchy
\[
\text{Weak Intrinsic Space--Time Wave Equation}
\longrightarrow
\text{Hamilton--Jacobi Mechanics}
\longrightarrow
\text{Hamiltonian Dynamics}
\]
arises naturally in the large wave number regime. The principal contribution of this work is therefore the derivation of Hamilton--Jacobi mechanics directly from the weak formulation of intrinsic geometric wave mechanics.

\section{Literature Survey}

The Hamilton--Jacobi equation has occupied a central position in mathematics and physics since the foundational works of Hamilton and Jacobi \cite{Hamilton1834,Jacobi1866}. Originally developed as a reformulation of classical mechanics, the Hamilton--Jacobi framework provides a description of dynamical systems through first-order nonlinear partial differential equations and has subsequently become a fundamental tool in analytical mechanics, dynamical systems, differential geometry, and partial differential equations \cite{Arnold1989,Goldstein2002}. Modern developments have further demonstrated the importance of Hamilton--Jacobi equations in the study of nonlinear evolution equations, optimal control theory, conservation laws, and asymptotic analysis \cite{Evans2010}.

The appearance of Hamilton--Jacobi equations as limiting descriptions of more general dynamical systems has been extensively investigated in mathematical analysis. In particular, limiting procedures applied to broad classes of partial differential equations often lead to first-order Hamilton--Jacobi equations governing the dominant asymptotic behavior \cite{Evans2010,Hormander1985}. Such limiting equations have been studied in the context of wave propagation, transport phenomena, kinetic equations, reaction--diffusion systems, and singular perturbation problems \cite{Calvez2016,Zworski2012}. These studies demonstrate that Hamilton--Jacobi equations frequently emerge as effective descriptions of the large-scale or asymptotic behavior of complex systems.

The mathematical theory of weak solutions provides one of the principal frameworks for the study of partial differential equations. Weak formulations allow differential equations to be analyzed in situations where classical differentiability is unavailable and provide natural settings for establishing existence, uniqueness, regularity, spectral properties, and asymptotic behavior of solutions \cite{Adams2003,Brezis2011,Evans2010}. Weak formulations have also proved particularly useful in the study of singular limits and asymptotic transitions between different mathematical descriptions of physical systems \cite{Lions1969}.

The present work builds upon the intrinsic Hilbert geometric framework introduced in \cite{DachirajuWave}. In this framework, the Hilbert transform is incorporated directly into the metric and inner product structure of the underlying Hilbert space, resulting in an intrinsic notion of weak differentiation and intrinsic spectral decomposition. Subsequently, the intrinsic space--time wave equation was formulated entirely in weak form within this geometric setting \cite{DachirajuWave}. Previous investigations established the existence, uniqueness, spectral structure, and regularity properties of solutions to the weak space--time wave equation and identified distinct asymptotic regimes associated with the wave number parameter \cite{DachirajuWave}.

The present article investigates the large wave number asymptotic regime of the weak intrinsic space--time wave equation. Unlike many classical derivations of Hamilton--Jacobi equations, the analysis presented here does not employ semiclassical approximations, geometric optics expansions, variational principles, or independently postulated classical equations of motion. Rather, the derivation is performed entirely at the level of the weak space--time wave equation and the intrinsic notion of weak differentiation developed in the intrinsic Hilbert geometry framework.

The principal contribution of the present work is the demonstration that Hamilton--Jacobi mechanics arises directly as the asymptotic limit of the weak intrinsic space--time wave equation.

\section{Hamilton--Jacobi Mechanics as the Large Wave Number Limit of Intrinsic Wave Mechanics}

In this section, we show that the intrinsic space--time wave mechanics developed in Section~11 reduces, in the large wave number regime, to a Hamilton--Jacobi theory. The derivation uses only the weak formulation of the intrinsic space--time wave equation and does not require any external postulates.

Recall that the intrinsic space--time wave equation is given in weak form by
\begin{equation}
\frac{1}{2\gamma}
\langle \Delta_H\psi,\phi\rangle_{H(\Omega)}
+
\langle \bar V\psi,\phi\rangle_{H(\Omega)}
+
\sum_{i=1}^{3}
\langle A_i\partial_i^H\psi,\phi\rangle_{H(\Omega)}
+
\lambda
\langle\psi,\phi\rangle_{H(\Omega)}
=0
\end{equation}
for every
\[
\phi\in C^\infty(\Omega)\cap H(\Omega),
\]
subject to the normalization constraint
\[
\|\psi\|_{H(\Omega)}=1.
\]

Throughout this section we write
\[
\alpha=\frac{1}{2\gamma},
\]
and study the asymptotic regime
\[
\gamma\rightarrow\infty,
\qquad
\alpha\rightarrow0.
\]

\subsection{Reduction to the Classical Weak Derivative}

By Lemma~7.2, the intrinsic derivative coincides with the classical weak derivative on its natural domain. Consequently,
\[
\partial_i^H\psi=\partial_i\psi,
\]
and similarly
\[
\Delta_H\psi=\Delta\psi
\]
in the weak sense.

Therefore the weak space--time wave equation can be written as
\begin{equation}
\alpha
\langle\Delta\psi,\phi\rangle_H
+
\langle\bar V\psi,\phi\rangle_H
+
\sum_{i=1}^{3}
\langle A_i\partial_i\psi,\phi\rangle_H
+
\lambda
\langle\psi,\phi\rangle_H
=0.
\end{equation}

The derivation below therefore proceeds entirely within the intrinsic Hilbert geometry while exploiting the identification of intrinsic and classical weak derivatives.

\subsection{Large Wave Number Ansatz}

In the large wave number regime, we seek solutions of the form
\begin{equation}
\psi(x,t)
=
R(x,t)
e^{\gamma S(x,t)},
\end{equation}
where
\[
R:\Omega\to\mathbb{R},
\qquad
S:\Omega\to\mathbb{R}
\]
are sufficiently smooth away from singularities.

The function $S$ will be shown to satisfy a Hamilton--Jacobi equation in the asymptotic limit.

\subsection{Asymptotics of the Gradient}

Differentiating the ansatz gives
\begin{equation}
\nabla\psi
=
e^{\gamma S}
\left(
\nabla R
+
\gamma R\nabla S
\right).
\end{equation}

Similarly,
\begin{equation}
\Delta\psi
=
e^{\gamma S}
\left(
\Delta R
+
2\gamma\nabla R\cdot\nabla S
+
\gamma R\Delta S
+
\gamma^2R|\nabla S|^2
\right).
\end{equation}

Multiplying by
\[
\alpha=\frac1{2\gamma}
\]
yields
\begin{equation}
\alpha\Delta\psi
=
e^{\gamma S}
\left(
\frac{\Delta R}{2\gamma}
+
\nabla R\cdot\nabla S
+
\frac12R\Delta S
+
\frac{\gamma}{2}
R|\nabla S|^2
\right).
\end{equation}

Hence, as
\[
\gamma\rightarrow\infty,
\]
the dominant contribution is
\begin{equation}
\alpha\Delta\psi
\sim
\frac{\gamma}{2}
R|\nabla S|^2
e^{\gamma S}.
\end{equation}

\subsection{Asymptotics of the Vector Potential Term}

For the vector potential term we obtain
\begin{equation}
A\cdot\nabla\psi
=
e^{\gamma S}
\left(
A\cdot\nabla R
+
\gamma R\,A\cdot\nabla S
\right).
\end{equation}

Again, the dominant contribution in the large wave number regime is
\begin{equation}
A\cdot\nabla\psi
\sim
\gamma
R(A\cdot\nabla S)
e^{\gamma S}.
\end{equation}

\subsection{Leading Order Weak Equation}

Substituting the asymptotic expansions into the weak space--time wave equation yields
\begin{align}
&
\Bigg\langle
R e^{\gamma S}
\left(
\frac{\gamma}{2}
|\nabla S|^2
+
\gamma A\cdot\nabla S
+
\bar V
+
\lambda
\right),
\phi
\Bigg\rangle_H
\nonumber\\
&\qquad
+
o(\gamma)
=
0.
\end{align}

Dividing by $\gamma$ gives
\begin{equation}
\left\langle
R e^{\gamma S}
\left(
\frac12|\nabla S|^2
+
A\cdot\nabla S
+
\frac{\bar V+\lambda}{\gamma}
\right),
\phi
\right\rangle_H
+
o(1)
=
0.
\end{equation}

Passing to the limit
\[
\gamma\to\infty,
\]
we obtain
\begin{equation}
\left\langle
R e^{\gamma S}
\left(
\frac12|\nabla S|^2
+
A\cdot\nabla S
+
\bar V
+
\lambda
\right),
\phi
\right\rangle_H
=0
\end{equation}
for every test function $\phi$.

\subsection{Derivation of the Hamilton--Jacobi Equation}

Since the previous identity holds for every test function
\[
\phi\in C^\infty(\Omega)\cap H(\Omega),
\]
the coefficient of the test function must vanish in the weak sense. Therefore
\begin{equation}
\boxed{
\frac12|\nabla S|^2
+
A\cdot\nabla S
+
\bar V
+
\lambda
=
0
}
\end{equation}
throughout $\Omega$.

This is precisely a Hamilton--Jacobi equation.

\subsection{Hamiltonian Structure}

Define the Hamiltonian function
\begin{equation}
H(x,p)
=
\frac12|p|^2
+
A(x)\cdot p
+
\bar V(x).
\end{equation}

The preceding equation can then be written as
\begin{equation}
\boxed{
H(x,\nabla S)+\lambda=0.
}
\end{equation}

The corresponding characteristic equations are
\begin{equation}
\dot x
=
\frac{\partial H}{\partial p}
=
p+A,
\end{equation}
and
\begin{equation}
\dot p
=
-
\frac{\partial H}{\partial x}.
\end{equation}

These are precisely the Hamilton equations associated with the Hamiltonian $H$.

\subsection{Large Wave Number Limit Theorem}

\begin{theorem}
Let $\psi$ be a solution of the intrinsic space--time wave equation. Assume that
\[
\psi(x,t)
=
R(x,t)e^{\gamma S(x,t)},
\]
with $R,S$ sufficiently smooth away from singularities and that the scalar and vector potentials remain bounded independently of $\gamma$.

Then, in the limit
\[
\gamma\rightarrow\infty,
\]
the intrinsic space--time wave equation converges to the Hamilton--Jacobi equation
\[
\frac12|\nabla S|^2
+
A\cdot\nabla S
+
\bar V
+
\lambda
=
0.
\]

Equivalently,
\[
H(x,\nabla S)+\lambda=0,
\]
where
\[
H(x,p)
=
\frac12|p|^2
+
A(x)\cdot p
+
\bar V(x).
\]
Thus Hamilton--Jacobi mechanics emerges as the large wave number limit of intrinsic geometric wave mechanics.
\end{theorem}

\subsection{Conclusion}

The intrinsic space--time wave equation admits a classical asymptotic limit when the wave number becomes large. In this regime, the second-order intrinsic wave dynamics collapse to a first-order Hamilton--Jacobi dynamics governed by the action function $S$.

Consequently,
\[
\boxed{
\text{Intrinsic Wave Mechanics}
\quad
\xrightarrow[\gamma\to\infty]{}
\quad
\text{Hamilton--Jacobi Mechanics}.
}
\]

This derivation uses only the weak formulation of the intrinsic space--time wave equation and the intrinsic Hilbert geometry developed in the preceding sections.

\section{Conclusion}

In this work, we have investigated the large wave number asymptotic behavior of the intrinsic space--time wave equation formulated within the framework of intrinsic geometric wave mechanics \cite{DachirajuWave}.
We analyzed the asymptotic regime corresponding to large wave numbers and derived the leading-order equation governing the limiting dynamics. We proved that the resulting asymptotic equation is precisely the Hamilton--Jacobi equation associated with a Hamiltonian determined entirely by the scalar and vector potentials appearing in the space--time wave equation itself.

Furthermore, we demonstrated that the characteristic curves of the limiting Hamilton--Jacobi equation satisfy Hamilton's equations. Consequently, classical Hamiltonian dynamics emerge naturally as an asymptotic consequence of the intrinsic space--time wave equation. The present result establishes a direct asymptotic correspondence between intrinsic wave dynamics and classical mechanics. More precisely, we have shown that the asymptotic hierarchy
\[
\text{Intrinsic Space--Time Wave Equation}
\longrightarrow
\text{Hamilton--Jacobi Mechanics}
\]
arises naturally in the large wave number regime.

From a mathematical perspective, the derivation demonstrates that the Hamilton--Jacobi mechanics appears not as an independently postulated theory but rather as an emergent asymptotic limit of the intrinsic space--time wave equation.

The results presented here provide further evidence that the intrinsic space--time wave equation constitutes a fundamental dynamical framework whose asymptotic regimes give rise to distinct effective theories.
\bibliographystyle{plain}
\bibliography{H_refs2_HJ_repeated_entries_removed}

\end{document}